\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[width=6.25in,height=9.1in,footskip=29pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,66,116}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A quarter-power bound for finite Pierce expansions},
  pdfauthor={Jason Davies},
  pdfsubject={Uniform bounds for the iteration x maps to a mod x},
  pdfkeywords={Pierce expansion, iterated remainders, rank of evaluation matrices, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\cV}{\mathcal V}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert_\infty}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\lean}[1]{\texttt{\nolinkurl{#1}}}
\newcommand{\art}[2]{\href{#1}{\emph{#2}}}
\title{A quarter-power bound for\\finite Pierce expansions}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\texttt{jason@jasondavies.com}}}}
\date{13 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For integers $0<b<a$, let $P(a,b)$ be the number of steps taken by
$x\mapsto a\bmod x$ to reach zero from $b$. We prove, uniformly in $b$,
\[
 P(a,b)\le a^{1/4}\exp\!\left(\frac{L^2}{2\log 2}+O(L\log L)\right),
 \qquad L=\log\log a.
\]
For $s$ in a compact subinterval of $(0,1)$ we obtain a corresponding
bound for the visits to $[a^s,2a^s)$, with $1/4$ replaced by $s(1-s)$
and $\log 2$ by $\log(1/s)$. We evaluate monomials in the remainders
and quotients along consecutive segments of the orbit. An induction
on the segment length controls linear combinations of the rows.
Multiplication by a polynomial in the first remainder then separates
groups of rows at a small cost in rank. The bounds are formalised
in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Keep the dividend $a$ fixed. Starting with $b_0=b$, where $0<b<a$,
write
\begin{equation}\label{eq:orbit}
     a=q_i b_i+b_{i+1},\qquad 0\le b_{i+1}<b_i,
\end{equation}
as long as $b_i>0$. Let $P(a,b)$ be the first index $n$ with $b_n=0$.
Thus $P(a,b)$ counts the positive terms, including $b_0$. For instance,
the orbit $22,13,9,8,3,2,1,0$ gives $P(35,22)=7$~\cite{OPG}.
The quotients increase strictly since $a>(q_i+1)b_{i+1}$.
Iterating $b_i/a=(1-b_{i+1}/a)/q_i$ gives the finite Pierce
expansion~\cite{Pierce,Shallit}
\[
             \frac ba=\sum_{i=0}^{n-1}
                    \frac{(-1)^i}{q_0q_1\cdots q_i}.
\]

All logarithms are natural. Write $N=\log a$ and $L=\log N$.

\begin{theorem}\label{thm:global}
As $a\to\infty$, uniformly in the integer $0<b<a$,
\begin{equation}\label{eq:global}
 P(a,b)\le a^{1/4}\exp\!\left(\frac{L^2}{2\log 2}+O(L\log L)\right).
\end{equation}
\end{theorem}

No coprimality condition is needed. The exponent $1/4$ is the maximum
of a function of the size of the remainders. For real $1\le A\le a$
put
\[
 V(a,b,A)=\#\{0\le i<P(a,b): A\le b_i<2A\},
 \qquad s=\frac{\log A}{\log a}.
\]

\begin{theorem}\label{thm:local}
Fix $0<c<1/2$. As $a\to\infty$, uniformly in $0<b<a$ and $A$
with $c\le s\le1-c$,
\begin{equation}\label{eq:local}
 V(a,b,A)\le a^{s(1-s)}
       \exp\!\left(\frac{L^2}{2\log(1/s)}+O_c(L\log L)\right).
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:power}
For every $\eps>0$, uniformly in $0<b<a$ and $1\le A\le a$,
\[
       P(a,b)\ll_\eps a^{1/4+\eps},\qquad
       V(a,b,A)\ll_\eps a^{s(1-s)+\eps}.
\]
\end{corollary}

\subsection*{Earlier work}

Erd\H{o}s and Shallit \cite[p.~44]{ES} suggested that
$P(a,b)\ll(\log a)^2$. This question remains open~\cite{OPG}.
The maximum over $b$ is $\gg\log a$ infinitely often
\cite[Theorem~6]{ES} and $\gg\log a/\log\log a$ for every sufficiently
large $a$ \cite[Theorem~3]{Keselj}. See also
\cite[Theorem~1.2]{CP} and \cite[Theorem~1.5]{BGJK}.

Shallit \cite[Theorem~19]{Shallit} obtained a square-root upper bound.
Mays \cite[Algorithm~6]{Mays} studied the iteration among variants of
the division algorithm. Erd\H{o}s and Shallit \cite[Theorem~2]{ES}
used a divisor estimate to reach $a^{1/3+\eps}$, and
Ke\v{s}elj \cite[Theorem~2]{Keselj} obtained $O((a\log a)^{1/3})$.
Chase and Pandey \cite[Theorem~1.1]{CP} broke the exponent $1/3$
by estimating exponential sums, obtaining $1/3-2/177+\eps$.

The author's earlier work \cite[Theorem~1.1]{Davies} used Hankel
determinants and integer points on curves to obtain the exponent
\[
          \frac{41301-3\sqrt{82849}}{137480}+\eps
             =0.2941336553\ldots+\eps .
\]
It also gave $P(a,b)\ll a^{1/4}\sqrt{1+r}$ \cite[Theorem~1.5]{Davies},
where $r$ counts strict rises in the increments $q_{i+1}-q_i$.
That estimate is particularly useful when $r$ is small.
Theorem~\ref{thm:global} is independent of $r$.

Related questions concern the average over starting values~\cite{Ahn}
and the set of remainders attained at a fixed depth~\cite{BGJK,BV}.
Here we follow a single starting value through all depths.

\subsection*{Why a quarter power?}

Take an interval near $B=a^p$ with $0<p<1$. Put $q=1-p$ and $C=a/B$.
A remainder $x$ and its quotient $y$ have sizes about $a^p$ and
$a^q$. There are about $w/p+w/q=w/(pq)$ powers $x^u$ or $y^v$
of size up to $a^w$, counting the constant once. The normalised
variables $x/B$ and $y/C$ are nearly reciprocal. If they were
exact reciprocals, the powers would give consecutive Laurent
monomials. A linear combination could then vanish to order about
$w/(pq)$ at $x/B=1$. This would compensate for the size $a^w$
on an interval of relative width about $a^{-pq}$. Covering a dyadic
interval would cost about $a^{pq}$ such intervals.

The obstruction to treating the variables as reciprocals is also the
source of extra information. If $x'$ is the next remainder, then
$xy=a-x'$. For example, at $B=C=\sqrt a$ we have
\[
             -B(x/B-1)(y/B-1)=x+y-2B+x'/B.
\]
A small centred product introduces the \emph{next} remainder.
We keep a whole segment of consecutive divisions and give the
variables at each position a larger weight than at the preceding one.
The relation $xy=a-x'$ allows the weights to grow by a factor
$\lambda$ close to $1/p$ per step. With a cutoff of size
$N L^{O(1)}$, the logarithm of the number of choices at position
$i$ is then bounded by $\max(0,L-i\log\lambda)+O_c(\log L)$ over
$O_c(L)$ positions. The second term in~\eqref{eq:local} comes from the sum
\[
        \sum_{i\ge0}\max(0,L-i\log\lambda)
                =\frac{L^2}{2\log\lambda}+O_c(L).
\]

To turn this monomial count into a bound for the number of starts,
we take a row for each start and a column for each monomial. As in
the determinant method~\cite{BP}, we use integrality together with
real estimates on columns. Section~\ref{sec:separation} shows how
a polynomial in one injective coordinate makes the rank nearly
additive on separated groups of rows. To find suitable bounded
columns, we must control terms beyond the cutoff introduced by
centring. We do this by induction on linear combinations of rows
in Section~\ref{sec:dual}, then pass to columns by duality.

\section{Separating two sets of rows}\label{sec:separation}

A column on a finite set $\Omega$ is a real-valued function on
$\Omega$. Its norm $\norm f$ is the largest absolute value of an entry.
For a column space $\cV$ and a set $S\subseteq\Omega$ write
$r_{\cV}(S)$ for the dimension of the restriction of $\cV$ to $S$.
We will need the following property, for a number $K\ge0$.

\begin{quote}
For every nonempty $S\subseteq\Omega$, there are $r_{\cV}(S)$ columns
in $\cV$, each of norm at most $e^K$ on \emph{all} of $\Omega$,
and a square minor of these columns on $S$ of absolute value at
least one.
\end{quote}

The columns may depend on $S$. The bound outside $S$ will control
the off-diagonal blocks in the next proof.

\begin{lemma}\label{lem:split}
Let $\cV\subseteq\cV'$ be column spaces, with $\cV$ containing the
constant column $1$ and satisfying the property above. Suppose that
$z$ takes distinct real values on the rows, and
$(z-z_0)^T\cV\subseteq\cV'$ for every real $z_0$, where $T\ge1$
is an integer. For any $m\ge8$ rows and any integer $J\ge2$, there
are disjoint subsets $U,V$ of those rows such that
\[
   |U|,|V|\le 3m/4,\qquad |U|+|V|\ge (1-1/J)m,
\]
and
\begin{equation}\label{eq:split}
 r_{\cV'}(U\cup V)\ \ge\
 \left(1-\frac{8J(K+\log(2m))}{T}\right)
 \bigl(r_{\cV}(U)+r_{\cV}(V)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put $k=\cl{m/4}$. Among the $m$ values of $z$, take a shortest
closed interval containing $k$ values. Write $z_0$ for its centre
and $D>0$ for its length. The interval of radius $D$ about $z_0$
contains at most $3(k-1)<3m/4$ values, since three intervals
of length $2D/3$ cover it. Divide $(D/2,D]$ into $J$ equal parts.
One part $(R,R+h]$, with $h=D/(2J)$, contains at most $m/J$ of the
distances $|z-z_0|$. Take $U$ with distance at most $R$ and $V$
with distance greater than $R+h$. Then $|U|\ge k$ and $|V|>m/4$,
which gives the stated size bounds.

Define
\[
      f(z)=\left(\frac{z-z_0}{\sqrt{R(R+h)}}\right)^T,\qquad
      E=\frac{T}{8J}.
\]
We have $|f|\le e^{-E}$ on $U$ and $|f|\ge e^E$ on $V$, since
$\log(1+h/R)\ge h/(R+h)\ge1/(2J)$.

Select columns and rows for $U$ and $V$ by the stated property.
Write $A$ for the columns selected for $U$ and $B$ for those
selected for $V$, each restricted to all the selected rows.
The square matrix $[A,f B]$ has order
$r=r_{\cV}(U)+r_{\cV}(V)\le m$ and rank at most $r_{\cV'}(U\cup V)$.
Divide the rows from $V$ by their respective values of $f$. The
resulting matrix has the form
\[
 M=\begin{pmatrix} A_U & f_U B_U\\ f_V^{-1} A_V & B_V \end{pmatrix},
 \qquad
 M_0=\begin{pmatrix} A_U & 0\\ 0 & B_V\end{pmatrix},
\]
where multiplication by $f$ is row by row. Thus $|\det M_0|\ge1$,
the entries of $M$ are at most $e^K$ in absolute value, and those
of $M_0-M$ are at most $e^{K-E}$.

If $\rk M=r-d$, expand $\det M_0$ by writing each column as a
column of $M$ plus a column of $M_0-M$. A nonzero term uses at
least $d$ columns of the difference. Expanding each such determinant
over permutations gives
\[
              1\le |\det M_0|\le 2^r r!\,e^{Kr-Ed}.
\]
Hence $Ed\le r(K+\log(2m))$, which proves~\eqref{eq:split}.
\end{proof}

\section{Consecutive divisions and their weights}\label{sec:grades}

Fix $c,s,A$ as in Theorem~\ref{thm:local}, and set $t=s(1-s)$.
All estimates from here to the proof of that theorem are uniform
in the stated range. We always take $a$ sufficiently large in
terms of $c$.

\subsection*{The rows}

Consider a block of consecutive remainders in $[A,2A)$ with minimum
$B$ and maximum at most $(1+a^{-t}/64)B$. Write
\[
       p=\frac{\log B}{N},\qquad q=1-p,\qquad C=a/B.
\]
Thus $B=a^p$, $C=a^q$, $p,q\ge c/2$ and
\begin{equation}\label{eq:pq}
       0\le p-s\le\frac{\log 2}{N},\qquad
       |pq-t|\le\frac{\log 2}{N}.
\end{equation}

A row begins at a position in this block and records $n+1$
successive remainders $x_0,\ldots,x_n$ in the block, together
with their quotients $y_0,\ldots,y_n$. We will choose $n$ below.
Rows may overlap. On any nonempty set of these rows, use the same
notation $x_i,y_i$ for the resulting integer columns. For $0\le i<n$ we have
\begin{equation}\label{eq:link}
                         x_i y_i=a-x_{i+1}.
\end{equation}
At every position, including $i=n$,
\begin{equation}\label{eq:box}
          \norm{x_i/B-1},\ \norm{y_i/C-1}\le a^{-t}/16.
\end{equation}
Indeed $a/x_i-1<y_i\le a/x_i$ gives
$0\le1-y_i/C\le a^{-t}/64+1/C$, and
$1/C<2a^{s-1}=2a^{-t-(1-s)^2}$.
Every tail of a row satisfies the corresponding shorter list
of conditions.

\subsection*{Ordering the powers}

Suppress the subscript $i$. Exponents $u,v$ are nonnegative integers.
Call $x^u y^v$ \emph{pure} if $uv=0$. Order the pure powers by increasing weight
$pu+qv$, putting a power of $y$ first in a tie and listing the
constant just once. Write
\[
  D_j=x^{u_j}y^{v_j},\qquad w_j=pu_j+qv_j,\qquad j=0,1,\ldots .
\]
The first $j+1$ signed exponents $u_k-v_k$ form an integer interval
$[-Q_j,P_j]$. At each step one endpoint is extended by one.
In particular
\begin{equation}\label{eq:order}
  P_j+Q_j=j,\qquad w_j\le pq(j+1).
\end{equation}
In fact $w_j\le p(P_j+1)$ and $w_j\le q(Q_j+1)$, and one of
$w_j=pP_j$, $w_j=qQ_j$ holds. Adding the two bounds on $w_j/p$
and $w_j/q$, with the corresponding equality, proves~\eqref{eq:order}.

Every $x^u y^v$ can be written uniquely as $D_j(xy)^h$ with
$h=\min(u,v)$. Define
\begin{equation}\label{eq:grade}
 \tau=L^{-2},\quad \lambda=\frac{1}{s+1/L},\quad
 g_j=w_j+2\tau j,\quad
 g\bigl(D_j(xy)^h\bigr)=g_j+(1+\tau)h.
\end{equation}
The extra $2\tau j$ separates powers even when their weights are equal.
We call $g$ the grade at one position. For a monomial
$M=\prod_{i=0}^n x_i^{u_i}y_i^{v_i}$ use the total grade
\[
                 \sigma(M)=\sum_{i=0}^n\lambda^i
                                     g(x_i^{u_i}y_i^{v_i}).
\]
We grade the formal monomial before evaluation. When working on
the tail starting at position $1$, restart the weights at $1$.
If $U$ is at the first position and $M$ on the tail, the combined
grade is $g(U)+\lambda\sigma(M)$.

\begin{lemma}\label{lem:grade}
For a constant $G=p+O_c(\tau)$ we have
\[
       g(xU)\le g(U)+G,\qquad
       \lambda G\le1,\qquad \lambda\ge1+c/2.
\]
Moreover $\norm M\le a^{\sigma(M)}$ for all monomials $M$.
\end{lemma}

\begin{proof}
For $x^u$ the index is $u+\fl{pu/q}$, by the tie convention.
Multiplication by $x$ on the nonnegative side increases the index
by at most $1+\cl{p/q}$. On the negative side it decreases the
index and increases $h$ by one. In both cases the ordinary weight
increases by $p$. Thus $G=p+2\tau(1+\cl{p/q})$ suffices. By
\eqref{eq:pq}, $G\le s+1/L$ for large $a$, giving the claims on
$\lambda$.

For $U=D_j(xy)^h$ we have $\norm U\le 2^j a^{w_j+h}$ since
$x\le2B$, $y\le C$ and $xy\le a$. Now $2\le a^{2\tau}$, so
$\norm U\le a^{g(U)}$. Multiply over the positions.
\end{proof}

\section{Controlling the terms beyond a cutoff}\label{sec:dual}

On a finite set of rows let $\ell$ be a real linear functional on
the columns. Use the norm
$\|\ell\|=\sup_{\norm f\le1}|\ell(f)|$. Define
\[
 m_S(\ell)=\sup_{\sigma(M)<S}\frac{|\ell(M)|}{a^{\lambda\sigma(M)}},
 \qquad
 m(\ell)=\sup_M\frac{|\ell(M)|}{a^{\lambda\sigma(M)}}.
\]
Both suprema run over monomials in the available positions, with
an empty supremum taken to be zero. Lemma~\ref{lem:grade} gives
$m(\ell)\le\|\ell\|$. Both $m_S$ and $m$ are subadditive.
The factor $\lambda$ in these denominators
will allow for multiplication by the next remainder.

Put $F=NL^7$ and $\alpha=c/2$. Let $n_*$ be the least nonnegative
integer with $\alpha\lambda^{n_*}>F$. Thus $n_*=O_c(L)$.
We will ultimately apply the following estimate with $n=n_*$ and
with $S$ equal to the grade of a single column.

\begin{proposition}\label{prop:dual}
On rows with positions $0,\ldots,n$, where $0\le n\le n_*$, suppose
\[
                    0\le S\le F,\qquad S\le\alpha\lambda^n .
\]
Then
\begin{equation}\label{eq:dual}
        m(\ell)\le 2^n m_S(\ell)+a^{2n+1-\lambda S}\|\ell\|.
\end{equation}
\end{proposition}

In particular, if $\ell$ vanishes on monomials below grade $S$, then
$|\ell(M)|\le a^{2n+1}\|\ell\|$ at grade $S$. To see why the
estimate extends to \emph{all} grades as in~\eqref{eq:dual}, we
first record the calculation at one position.

\subsection*{A centred product}

Suppose $n\ge1$. When passing to the tail, keep the original row
labels. For a column $U$ at the first position write $\ell_U(f)=\ell(Uf)$.
The quantities $m(\ell_U)$ and $m_b(\ell_U)$ use the grades on the tail.
In particular, multiplying a monomial on the tail by $x_1$ costs at
most $G$ in that grade. Therefore, by~\eqref{eq:link},
\begin{equation}\label{eq:pair}
           m(\ell_{Uxy})\le(a+a^{\lambda G})m(\ell_U)
                              \le 2a\,m(\ell_U),
\end{equation}
where $x=x_0$ and $y=y_0$. Indeed, apply $\ell_U$ to
$(a-x_1)M$ and divide by $a^{\lambda\sigma(M)}$.

For the fixed cutoff $S$ write
\begin{equation}\label{eq:H}
        H_j=a^{g_j+(\lambda-1)S} .
\end{equation}
The factor $a^{(\lambda-1)S}$ accounts for the change in the weight
of the tail when we remove the first position. It cancels in
$H_j/H_k=a^{g_j-g_k}$.

\begin{lemma}\label{lem:centre}
For $0\le j\le N^2$ put
\[
 E_j=\pm a^{w_j}(x/B-1)^{P_j}(y/C-1)^{Q_j},
\]
choosing the sign so that the coefficient of $D_j$ is one.
Then $\norm{E_j}\le a$. If $D\ge0$ and
$m(\ell_{D_k})\le H_kD$ for every $k<j$, then
\begin{equation}\label{eq:centre}
              m(\ell_{E_j}-\ell_{D_j})\le \rho H_j D,
               \qquad \rho=e^{-\tau N}.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:box}, \eqref{eq:order} and~\eqref{eq:pq},
\[
       \norm{E_j}\le a^{w_j-tj}16^{-j}\le a^{pq}8^{-j}\le a .
\]
Expand the product. For $0\le u\le P_j$, $0\le v\le Q_j$, the
absolute coefficient of $x^u y^v$ is
\begin{equation}\label{eq:binom}
              \binom{P_j}{u}\binom{Q_j}{v} a^{w_j-pu-qv}.
\end{equation}
Write $x^u y^v=D_k(xy)^h$. The signed exponent $u-v$ belongs to
$[-Q_j,P_j]$, so $k\le j$. When $j>0$, the exponent of $D_j$ is
the newly added endpoint. It is attained only by $(u,v)=(u_j,v_j)$,
with $h=0$, and~\eqref{eq:binom} is then one. The case $j=0$ gives
$E_0=D_0=1$.

For any other term let $d=j-k\ge1$. If $u\ge v$, then $P_k=u-v$,
including $P_0=0$ in case of equality. Thus
\[
       h=v\le P_j-u+v=P_j-P_k\le d,\qquad
       \binom{P_j}{u}\binom{Q_j}{v}\le (j+1)^d.
\]
The second inequality uses the complementary index $P_j-u$ in
the first binomial coefficient. For $v>u$, use $Q_k=v-u$ and the
complementary index $Q_j-v$ in the second.

Now $pu+qv=w_k+h$. Applying~\eqref{eq:pair} $h$ times, the contribution
of this term to the left side of~\eqref{eq:centre} is at most
\[
    (j+1)^d a^{w_j-w_k-h}(2a)^h H_k D
       \le \bigl(2(j+1)a^{-2\tau}\bigr)^d H_jD.
\]
There are at most $(j+1)^2$ terms. Since $j\le N^2$ and
$\tau N=N/L^2$ grows faster than $L$, their total is at most
$\rho H_jD$ for large $a$.
\end{proof}

\subsection*{Induction on the number of divisions}

\begin{proof}[Proof of Proposition~\ref{prop:dual}]
Induct on $n$. For $n=0$ we have $\lambda S\le\lambda\alpha\le1$,
so $m(\ell)\le\|\ell\|$ suffices. For $n\ge1$ put
\[
                 D=2^n m_S(\ell)+a^{2n+1-\lambda S}\|\ell\|.
\]
We claim that
\begin{equation}\label{eq:head}
                        m(\ell_{D_j})\le H_j D
                             \quad(j\ge0).
\end{equation}
We prove this by induction on $j$. For $j>N^2$ we can
use the slack in the grade directly. Indeed, $\tau j>F$ for large
$a$, and $2\le a^\tau$. Hence
\[
 m(\ell_{D_j})\le\|\ell_{D_j}\|\le 2^ja^{w_j}\|\ell\|
        \le a^{g_j-S}\|\ell\|\le H_jD .
\]
For $j\le N^2$, the induction on $j$ gives~\eqref{eq:centre}.

Set $b'=\max(0,S-g_j)/\lambda$.
For $\sigma(M)<b'$ on the tail we have
$g_j+\lambda\sigma(M)<S$ on the full row. It follows that
\begin{equation}\label{eq:low}
 m_{b'}(\ell_{D_j})\le H_j m_S(\ell).
\end{equation}
Indeed the left side vanishes if $b'=0$. Otherwise the change in
normalisation costs at most
$a^{\lambda g_j+(\lambda^2-\lambda)b'}=H_j$.

It is important to apply the induction on $n$ to
$\ell_{E_j}$, whose norm is at most $a\|\ell\|$.
Its low moments are controlled by~\eqref{eq:low} and~\eqref{eq:centre}.
Since $b'\le\alpha\lambda^{n-1}$ and $b'\le F$, this gives
\begin{align*}
 m(\ell_{D_j})
 &\le m(\ell_{E_j})+\rho H_j D\\
 &\le 2^{n-1}H_j m_S(\ell)
       +a^{2n-\lambda b'}\|\ell\|
       +(2^{n-1}+1)\rho H_jD .
\end{align*}
The first two terms together are at most $H_jD/2$, since
$a^{-\lambda b'}\le a^{g_j-S}=H_j a^{-\lambda S}$ and $a\ge2$.
Also $(2^{n-1}+1)\rho=o(1)$ uniformly for $n\le n_*$.
This completes the induction on $j$.

Finally, take any monomial $D_j(xy)^hM$ with $M$ on the tail.
Write $R=g_j+(1+\tau)h+\lambda\sigma(M)$ for its total grade.
If $R<S$, the desired bound follows from $m_S(\ell)\le D$.
If $R\ge S$, then~\eqref{eq:pair}, \eqref{eq:head} and $2\le a^\tau$ give
\begin{align*}
 |\ell(D_j(xy)^hM)|
 &\le (2a)^h a^{\lambda\sigma(M)} H_jD\\
 &\le a^{R+(\lambda-1)S}D
 \le a^{\lambda R}D .
\end{align*}
This proves~\eqref{eq:dual}.
\end{proof}

\section{Rank and the number of starts}\label{sec:rank}

Take $n=n_*$ and use all starts of the prescribed rows in the
block. For $0\le S\le F$, let $\cV(S)$ be the space spanned by the
columns of monomials of grade at most $S$. There are finitely many,
since each exponent costs at least $c/2$ per unit in ordinary weight.

\begin{lemma}\label{lem:minor}
For $0\le S\le F$, the space $\cV(S)$ has the property
of Section~\ref{sec:separation} with $K=(2n+2)N$.
\end{lemma}

\begin{proof}
Fix a nonempty subset of the rows. Read the monomials by nondecreasing
grade, breaking ties arbitrarily. Keep a column when it increases
the rank on the subset. Choose rows in the subset on which the
retained columns give a nonsingular square matrix. Its determinant
is a nonzero integer.

For each retained monomial $M$ of grade $S_0$, subtract its orthogonal
projection onto the span of \emph{all} monomials of grade strictly
below $S_0$, using the Euclidean inner product on \emph{all} rows.
Call the resulting column $R$. On the chosen subset the subtracted
column lies in the span of the preceding retained columns. Thus the
change on the square matrix is triangular with unit diagonal and
preserves its determinant.

For $\ell(f)=\langle R,f\rangle$ we have $m_{S_0}(\ell)=0$.
Proposition~\ref{prop:dual} gives
\[
      \|R\|_2^2=\ell(M)
         \le a^{2n+1}\|\ell\|
         \le a^{2n+1}\sqrt a\,\|R\|_2 ,
\]
where the last inequality uses Cauchy--Schwarz and the fact that
there are at most $a$ starts. Hence $\norm R\le e^K$.
\end{proof}

\begin{lemma}\label{lem:count}
If there is at least one row, then
\[
         \log\dim\cV(F)\le
         \frac{L^2}{2\log\lambda}+O_c(L\log L).
\]
\end{lemma}

\begin{proof}
Call a monomial pure if it is pure at every position. Such monomials
of grade at most $F$ span $\cV(F)$. Indeed no nonconstant power at
position $n$ can occur, since $\lambda^n\alpha>F$. For $i<n$,
replacing a factor $x_iy_i$ by $a-x_{i+1}$ lowers the total degree
in each resulting term. The grade decreases by
$(1+\tau)\lambda^i$ on removing the pair, and inserting $x_{i+1}$
costs at most $G\lambda^{i+1}\le\lambda^i$ by
Lemma~\ref{lem:grade}. Repeating proves the assertion.

At position $i<n$ there are at most $1+4F\lambda^{-i}/c$ pure
choices. Since $F\lambda^{-i}\ge\alpha$ there, we get
\begin{align*}
 \log\dim\cV(F)
   &\le \sum_{i=0}^{n-1}\log(1+4F\lambda^{-i}/c)\\
   &\le n\log F-\frac{n(n-1)}2\log\lambda+O_c(n)\\
   &=\frac{(\log F)^2}{2\log\lambda}+O_c(\log F).
\end{align*}
Here $n=(\log F)/\log\lambda+O_c(1)$. Now $\log F=L+7\log L$.
\end{proof}

\begin{proposition}\label{prop:block}
The number of remainders in the block is at most
\[
          \exp\!\left(\frac{L^2}{2\log\lambda}+O_c(L\log L)\right).
\]
\end{proposition}

\begin{proof}
Let $m_0$ be the number of starts. If $m_0<8$, the block has at
most $n+7$ terms and we are done. Otherwise choose
\[
 m=\min\bigl(m_0,\fl{\exp(L^{5/2})}\bigr)
\]
of the rows. This preliminary restriction keeps the depth of the
following subdivision within the available grade.

Take $J=\cl L$ and $T=\cl{NL^4}$. The first remainder $z=x_0$
is distinct on the rows. Since $G\le1$, Lemma~\ref{lem:grade} gives
\[
           (z-z_0)^T\cV(S-T)\subseteq\cV(S)
                  \qquad(T\le S\le F).
\]
By Lemma~\ref{lem:minor}, the rank factor in~\eqref{eq:split} is
at least $1-1/L$ for large $a$, since $K=O_c(NL)$ and $m\le a$.
The retained fraction of the rows is also at least $1-1/L$.

Start with the $m$ chosen rows at grade $F$. Split any group
of at least eight rows at grade $S$ using Lemma~\ref{lem:split}
with spaces $\cV(S-T)$ and $\cV(S)$, and assign grade $S-T$ to
each child.

Each child has at most three quarters of the parent's size.
Since $4\log(4/3)>1$, the depth is at most $h=\cl{4\log m}$.
This procedure is possible because $hT=O(NL^{13/2})\le F$ for
large $a$.

At a terminal group the rank is at least its size divided by eight,
by the constant column. At each split, the rank on the parent is at least $1-1/L$ times the
sum of the child ranks. The sum of the child sizes is at least
$1-1/L$ times the parent size. Induction back up the tree gives
\[
                 \dim\cV(F)\ge \frac m8(1-1/L)^{2h}.
\]
It follows that $(1-O(1/L))\log m\le\log\dim\cV(F)+O(1)$.
Applying Lemma~\ref{lem:count}, we obtain
\[
                 \log m\le \frac{L^2}{2\log\lambda}+O_c(L\log L).
\]
As $\log\lambda$ is bounded away from zero in terms of $c$, this
excludes $m=\fl{\exp(L^{5/2})}$ for large $a$. Thus $m=m_0$.
Restoring the last $n=O_c(L)$ remainders proves the proposition.
\end{proof}

\section{Proof of the bounds}\label{sec:bounds}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Subdivide $[A,2A)$ into $\cl{64a^t}$ half-open intervals of equal
length. The visits to each nonempty one form a consecutive block
since the remainders decrease strictly. Its width is at most
$Aa^{-t}/64$, so Proposition~\ref{prop:block} applies. Summing gives
\[
         V(a,b,A)\le a^t
              \exp\!\left(\frac{L^2}{2\log\lambda}+O_c(L\log L)\right).
\]
Since $\lambda^{-1}=s+1/L$, we have
$1/\log\lambda=1/\log(1/s)+O_c(1/L)$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
Distinctness of the positive remainders and of their quotients gives
\begin{equation}\label{eq:ends}
                   V(a,b,A)\le\min(2A,a/A).
\end{equation}
Thus $s$ outside $[1/5,4/5]$ gives at most $2a^{1/5}$ terms
in any one interval.

On $[1/5,4/5]$ the function $s\mapsto1/(2\log(1/s))$ has bounded
derivative. With $d=|s-1/2|$ and a suitable absolute constant $H$,
\begin{align*}
 s(1-s)N+\frac{L^2}{2\log(1/s)}
   &\le \frac N4+\frac{L^2}{2\log 2}-Nd^2+HL^2d\\
   &\le \frac N4+\frac{L^2}{2\log 2}+\frac{H^2L^4}{4N}.
\end{align*}
The last term tends to zero. Apply Theorem~\ref{thm:local} with
$c=1/5$ and sum over $A=1,2,4,\ldots$ up to $a$. There are $O(N)$
such intervals, adding only $O(L)$ to the logarithm of the bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:power}]
The first estimate follows from~\eqref{eq:global} since $L^2=o(N)$.
For the second take $c=\min(1/5,\eps/2)$. Use~\eqref{eq:local} in
the interior, where $\log(1/s)$ is bounded below in terms of $\eps$,
and~\eqref{eq:ends} elsewhere, where $V(a,b,A)\le2a^c$.
The trivial bound $P(a,b)\le b$ absorbs the finitely many small
dividends into the constants.
\end{proof}

\section*{Formal verification and provenance}

The repository \url{https://github.com/jasondavies/pierce-quarter-power}
contains the Lean~4 proofs and instructions for checking them.
The six statements in the namespace \lean{PierceQuarter} concern
sequences of natural numbers satisfying the division rule through
the first zero. The declarations
\lean{exists_run} and \lean{unique_run} establish existence and
uniqueness up to that zero. Theorems~\ref{thm:global} and~\ref{thm:local}
are \lean{quarter_power} and \lean{dyadic}, with explicit quantifiers
for the error constants and thresholds.
The declarations \lean{uniform} and \lean{local_bound} give
Corollary~\ref{cor:power}.

The formal argument uses rounded logarithmic heights. It obtains
bounded columns by separation in the supremum norm and preserves
the determinant by minimising a sum of integer grades. In
Lemma~\ref{lem:minor} we used Euclidean projection and a greedy
choice of columns. Both proofs derive all the required
number-theoretic estimates.

Jason Davies initiated and directed this investigation.
GPT-6.3-Astra (OpenAI) developed the quarter-power argument and its Lean
formalisation, drafted and revised the manuscript, and performed
mathematical and bibliographic checks. The project reuses the
elementary orbit definitions and lemmas from the author's earlier
formalisation~\cite{Davies}.

\end{document}